\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[letterpaper,left=0.95in,right=0.95in,top=0.98in,bottom=0.94in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{fancyhdr}
\definecolor{deep}{HTML}{172E43}
\definecolor{accent}{HTML}{006C65}
\definecolor{pale}{HTML}{EDF6F4}
\definecolor{muted}{HTML}{465F70}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,pdftitle={A second term for Erdos problem 319}]{hyperref}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\heading}[1]{\par\vspace{3pt}{\sffamily\bfseries\color{deep}\fontsize{20}{23}\selectfont #1\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\vspace{3pt}{\sffamily\bfseries\large\color{accent}#1\par}\nobreak}
\newcommand{\lead}[1]{{\sffamily\bfseries\color{deep}#1}\enspace}
\newcommand{\panel}[1]{\par\vspace{1pt}{\setlength{\fboxsep}{10pt}\noindent\colorbox{pale}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}#1\end{minipage}}}\par\vspace{1pt}}
\newcommand{\source}[2]{\par\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{\sffamily\bfseries\color{accent}[#1]}#2\par}
\begin{document}
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\newcommand{\I}{I}
\newcommand{\norm}[1]{\left\|#1\right\|_2}
\newcommand{\Av}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\II}{\mathbf 1}
\newcommand{\vl}{\varepsilon}
\newcommand{\na}{\mathcal A}
\newcommand{\Pa}{\mathcal P}
\newcommand{\den}{\operatorname{den}}
\newcommand{\lbl}[1]{{\sffamily\bfseries\color{deep}#1}}
\pagenumbering{roman}
\vspace*{14pt}

{\sffamily\bfseries\fontsize{26}{29}\selectfont\color{deep}A second term for Erd\H os problem 319\par}
{\sffamily\large\color{accent}The deficit and stability of primitive signed reciprocal sums\par}
\vspace{5pt}
\sub{Abstract}
Let $c(N)$ be the largest size of a subset of $\{1,\ldots,N\}$ whose reciprocals can be assigned signs so that their sum is zero and no nonempty proper subsum vanishes under the same signs. With $H=e^\gamma\log\log N$, where $\gamma$ is Euler's constant, we prove
\[
 N-c(N)=\frac{N}{H}\bigl(\log H+1+o(1)\bigr).
\]
We also describe the larger sign class of every relation within $o(N/H)$ of the maximum. Up to $o(N/H)$ elements, it consists of the divisors of a single positive integer in the interval $(N/H,N]$.

The proof assigns each denominator $n$ the weight $\max(0,1-N/(Hn))$. The cost of omitting certain multiples then cancels the contribution of the smaller sign class. The error in this cancellation controls the distance to the divisor set.

\sub{Relation to earlier work}
Erd\H os and Graham [1] asked how large a primitive relation can be. An earlier construction of density one was proposed by popular\_12345 [2]. Howe, Huffman, Kohlmeyer and Kruer [3] identified the leading term $e^{-\gamma}N\log\log\log N/\log\log N$ of the deficit. We adapt their construction and modular estimates to obtain the next term $e^{-\gamma}(\gamma+1)N/\log\log N$. The exact representation argument uses their specialization of a result of Liu and Sawhney [4].

\sub{Formalization and disclosure}
The accompanying Lean 4.37.1 formalization proves the asymptotic and stability statements. It adapts parts of the proof library of Howe, Huffman, Kohlmeyer and Kruer and its dependencies. Page~8 identifies the main declarations and explains the local kernel replay and axiom audit.

OpenAI ChatGPT (Codex) selected the problem, searched the literature, developed the arguments, drafted this paper, wrote the new Lean code, adapted earlier proof sources and ran the checks. Additional AI agents contributed to the formalization and internal review. No claim of priority or independent peer review is made.
\vfill
{\small\color{muted}Keywords\quad Unit fractions, signed reciprocal sums, extremal number theory, stability.}
\clearpage
\pagenumbering{arabic}
\heading{The deficit and its second term}
A \emph{primitive signed relation} is a nonempty set \(A\subseteq[N]=\{1,\ldots,N\}\) with a fixed choice of signs \(\delta_n\in\{-1,1\}\) such that
\[
 \sum_{n\in A}\frac{\delta_n}{n}=0,\qquad
 \sum_{n\in U}\frac{\delta_n}{n}\ne0\quad(\varnothing\ne U\subsetneq A).
\]
Let \(c(N)\) be the largest possible cardinality, or zero if there is no such set. For a finite set \(E\) of positive integers write \(R(E)=\sum_{n\in E}1/n\). Throughout,
\[
 L=\log N,\qquad \lambda=\log L,\qquad \mu=\log\lambda,
 \qquad H=e^\gamma\lambda.
\]
All logarithms are natural and \(\gamma\) is Euler's constant.

\panel{\lead{Theorem 1.}
As \(N\to\infty\), the deficit satisfies
\[
 \boxed{\displaystyle N-c(N)=\frac{N}{H}\big(\log H+1+o(1)\big).}
\]
Equivalently, this is \(e^{-\gamma}N(\mu+\gamma+1+o(1))/\lambda\).}
\panel{\lead{Theorem 2.} Let \(P,B\) be the sign classes of a primitive relation for each sufficiently large \(N\), with \(|P|\le |B|\) and \(c(N)-|P|-|B|=o(N/H)\). There are positive integers \(D_N\) such that
\[
 \bigl|B\mathbin{\triangle}\{n\in[N]:n>N/H,\ n\mid D_N\}\bigr|=o(N/H).
\]
Here \(\triangle\) denotes symmetric difference.}
The leading equivalent \(e^{-\gamma}N\mu/\lambda\) appears in Theorem 1.1 of Howe, Huffman, Kohlmeyer and Kruer (HHKK) [3].

\sub{Where the extra term comes from}
Call the smaller sign class \(P\) and the larger \(B\). Certain prime powers missing from a least common multiple force \(B\) to avoid nearly all their multiples. If their reciprocal sum is \(\rho\), this costs about \(N\rho\) integers. The same prime powers allow \(P\) to have reciprocal sum at most \(H\rho+o(1)\).

The useful weight is \(w(n)=(1-N/(Hn))_+\). In an upper bound for \(|B|\), the cost \(N\rho\) cancels against \((N/H)R(B)\), since \(R(B)=R(P)\). The remaining sum of weights accounts for the constant term. For a construction, we start the large sign class near \(N/H\) and complete its sum with small denominators using only binary expansions and simultaneous congruences.

\sub{Outline}
Page 2 records the estimates used from HHKK. Pages 3 and 4 construct a relation with the required deficit. Pages 5 and 6 bound the mass of the smaller sign class. On page 7 the same weighted count yields the converse and stability. The argument is asymptotic and does not determine individual values of \(c(N)\).
\newpage
\heading{Exact representation and auxiliary bounds}
Write \(D_E=\lcm\{n:n\in E\}\), with \(D_\varnothing=1\), and \(E_q=\{n\in E:q\mid n\}\). In this section the ambient parameter is \(X\), and \(L_X=\log X,\ \lambda_X=\log L_X\). Define
\[
 S_X=X\exp(-6L_X^{4/5}).
\]
Call \(F\subseteq[X]\) \emph{clean} at scale \(X\) if each member has at most \(5\lambda_X\) prime factors counted with multiplicity, and every prime power \(q\) dividing any member satisfies
\[
 q\le S_X,\qquad qR(F_q)\ge L_X^{-1/25}.
\]
We use the following results of HHKK. Write \(S=S_N\) and \(\Theta=\Theta_N\) below.

\sub{Cleaning and representation \quad (Lemmas 2.2 and 2.3)}
Any \(E\subseteq[X]\) has a clean subset \(F\) obtained by removing
\(O(XL_X^{-1/25}\lambda_X)\) elements. If \(F\) is clean and
\[
 F\subseteq[XL_X^{-3/100},X],\qquad |F|\ge X/L_X^2,
\]
then every rational \(r>0\) whose reduced denominator divides \(D_F\) and for which
\[
 (1+1/L_X)r\le R(F)\le L_Xr
\]
is \(R(U)\) for some \(U\subseteq F\). This is the specialization of Liu--Sawhney, Proposition 5.2, given in HHKK, Appendix A. All thresholds are uniform in the set and target.

\sub{Smooth numbers \quad (Lemma 2.1)}
Write \(P^+(n)\) for the largest prime factor, with \(P^+(1)=1\). Uniformly for \(u\ge1\) and \(Y\to\infty\),
\[
 \Theta_X:=\sum_{\substack{S_X<q\le X\\q\text{ a prime power}}}\frac1q\ll L_X^{-1/5},
 \qquad
 \sum_{\substack{n>Y^u\\P^+(n)\le Y}}\frac1n\ll e^{-u}\log Y .
\]
\sub{Modular and sign bounds \quad (Lemmas 3.2 and 5.1)}
A finite set \(V\) is \emph{inverse-zero-free} modulo \(b\ge2\) if its members are units modulo \(b\) and no nonempty subset of their inverses sums to zero modulo \(b\). Uniformly for these sets,
\[
 \sum_{\substack{n\in V,\ n\le b\\ P^+(n)>(\log b)^3(1+\log\log b)^2}}\frac1n=O(1)
 \qquad (b\to\infty).
\]
If a primitive signed relation omits \(O(N\mu/\lambda)\) integers in \([N]\), then its smaller sign class has \(O(N\mu/\lambda)\) members.

We use the classical Mertens product \(\prod_{p\le y}(1-1/p)^{-1}=e^\gamma\log y+O(1)\), the prime number theorem and elementary harmonic estimates.

\newpage
\fontsize{10.4}{12.4}\selectfont
\setlength{\parskip}{4pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{4pt}
\heading{Forcing the positive terms to occur together}
We adapt the path of primes in HHKK, Lemma 4.1. We choose the target reciprocal sum to within \(o(1/\lambda)\) and specify the edge weights to make the constraint transparent.
Set \(m=\lfloor L/1000\rfloor\), \(D_0=\operatorname{lcm}(1,\ldots,m)\), \(J=\sum_{d\mid D_0}1/d\), \(K=D_0J\). Then
\[
 D_0=N^{1/1000+o(1)},\qquad J=H+O(1),\qquad K<N^{.002}.
\]
For the middle estimate, the divisor product differs from the Mertens product at \(m\) by a relative \(O(m^{-1/2})\). Indeed the sum of \(p^{-1-\lfloor\log_p m\rfloor}\) is \(O(m^{-1/2})\) by splitting at \(\sqrt m\).

Take consecutive primes \(\mathcal P\) starting just above \(N^{.01}\) and ending by \(N^{.02}\) when their reciprocal sum \(\sigma\) first reaches
\[
 (\log H+1/\lambda)/J.
\]
This is possible by Mertens' prime sum estimate, and the overshoot is \(O(N^{-.01})\). Put \(G=\prod_{p\in\mathcal P}p\). Include all \(pd\) for \(p\in\mathcal P,\ d\mid D_0\) in the positive set \(E\).

The available prime interval has reciprocal sum \(\log 2+o(1)\), whereas the target tends to zero. It requires at least two primes since each contributes at most \(N^{-.01}\).
\sub{Connecting the blocks}
Join the primes in a path. At each \(p\) assign positive integer weights \(w_{p,e}\) to the incident edges with sum \(p-K\). For each edge \(e=\{p,p'\}\), add to \(E\) a denominator \(pp't_e\), choosing \(t_e\) by
\[
 D_0/(p't_e)\equiv w_{p,e}\pmod p,\qquad
 D_0/(pt_e)\equiv w_{p',e}\pmod {p'} .
\]
The two congruences fix a unit class modulo \(pp'\). Take \(t_e\) coprime to \(G\) and at most \(N^{.08}\). Among the first \(M=\lceil N^{.03}\rceil\) positive representatives, at most \(M\sigma+|\mathcal P|=o(M)\) have a forbidden prime, since the other primes are coprime to the step. The largest representative is at most \(Mpp'\). The denominators in \(E\) are distinct since the primes of \(\mathcal P\) occurring in them identify a block or an edge.

In particular \(p-K\ge2\), so at an internal vertex we may assign \(1\) to one edge and \(p-K-1\) to the other. The selected denominators are at most \(N^{.12}\) for large \(N\).

\sub{Why a partial selection cannot work}
For any subset \(U\subseteq E\), reduction of \(pD_0R(U)\) modulo \(p\) counts the selected incident edge weights and the selected weights \(D_0/d\) in block \(p\). All are strictly positive and together sum to exactly \(p\). All rational congruences use inversion of denominators coprime to the modulus. Since every denominator in \(E\) has \(p\)-valuation at most one, a reduced denominator coprime to \(p\) forces the whole local selection to be empty or full. By connectivity,
\[
 \gcd(\operatorname{den} R(U),G)=1
 \quad\Longleftrightarrow\quad U=\varnothing\ \text{or}\ U=E .
\]
The edge masses sum to at most \(N^{-.01}\sigma\) by orienting the path and charging each edge to its initial prime. Therefore
\[
 r:=R(E)=\log H+1/\lambda+o(1/\lambda).
\]
All prime powers in the reduced denominator of \(r\) are at most \(Y=\lfloor N^{.1}\rfloor\), since after the primes of \(\mathcal P\) cancel the remaining denominator divides the least common multiple of \(D_0\) and the \(t_e\).

Here \(\den\) denotes the reduced denominator. To propagate the local rule, observe that selecting one edge forces both its endpoints to be full and hence their other incident edges to be selected. Selecting any block term forces the same conclusion at its own vertex.
\newpage
\heading{Completing the negative side exactly}
To form the negative set \(B_0\), take the integers in \([N/H,N]\) coprime to \(G\), excluding those divisible by a prime larger than \(N/L^{10}\) or by a power \(p^j>Y\) with \(j\ge2\). The count lost from the last two exclusions is \(O(N\lambda/L+N/\sqrt Y)\), by partial summation over primes and a geometric tail split at \(\sqrt Y\). Thus
\[
 N-|B_0|\le N/H+N\sigma+o(N/\lambda)
   =\frac N H(\log H+1+o(1)).
\]
Also \(R(B_0)=\log H+o(1)\) and \(R(B_0)\le\log H+O(H/N)\). Indeed each excluded prime of \(\mathcal P\) costs at most \((1+\log H)/p\) in this interval, so their total cost is \(O(\mu^2/\lambda)=o(1)\). The last two exclusions cost \(o(1)\) by multiplying their count by \(H/N\).

\sub{A binary expansion lemma}
Here is a binary observation used for exact completion. Let \(T\) be a power of two and \(q_i\le T\) pairwise coprime odd integers greater than one, \(1\le i\le s\). If \(u\) has denominator dividing \(T\prod q_i\) and \(s/T\le u<1\), write
\[
 u=\frac{c_0}T+\sum_i\frac{c_i}{Tq_i},\qquad
 0\le c_i<q_i,\quad 0\le c_0<T.
\]
Choose \(c_i\) to cancel the residue of \(T(\prod q_i)u\) modulo \(q_i\) after subtracting \(c_i\prod_{j\ne i}q_j\). The remainder is a multiple of \(1/T\) lying in \([0,1)\). Binary expansion now represents \(u\) by distinct unit fractions with denominators \(2^j\) or \(2^jq_i\), \(1\le2^j\le T\).

Indeed, \(\sum_i c_i/(Tq_i)\le s/T\). Each nonzero binary digit of \(c_i\) supplies a term \(1/(2^jq_i)\). Different odd parts separate the lists, and within one list each bit is used at most once.

\sub{Removing the primes above the threshold}
Take \(T\) to be the smallest power of two at least \(4L\), and take \(q_i\) to be the primes in \((L,4L]\). Write \(W=T\prod q_i\). Then \(W>N^2\) and \(s/T=o(1)\). For every prime \(Y<p\le N/L^{10}\), choose an integer \(M_p\in[W/3,2W/3]\) such that
\[
 pR(B_0)+M_p/(TW)\equiv0\pmod p.
\]
This is possible because the first rational is \(p\)-integral and \(p\nmid TW\). Represent \(M_p/W\) by the binary observation, then multiply all denominators by \(pT\). These new terms have largest prime factor \(p\), are coprime to \(G\), and have denominators at most \(pT^2(4L)=o(N/H)\). Distinct primes give disjoint sets. Their combined mass is \(O(\lambda/L)=o(1/\lambda)\). After adding them to \(B_0\) to obtain \(B_1\), all prime powers in the reduced denominator of \(R(B_1)\) are at most \(Y\). Indeed each large \(p\) occurs to the first power only and the congruence removes it, while no other correction reintroduces it.

The inequality \(W>N^2\) follows from \(\sum_{L<q\le4L}\log q=(3+o(1))L\) over primes. Each interval for \(M_p\) contains a complete residue system modulo \(p\). Also \(4L<\min\mathcal P\) and \(\max\mathcal P<Y\). Each correction contributes at most \(1/(pT)\), and its small prime powers are at most \(\max(T^2,4L)<Y\).
\sub{Filling the remaining difference}
Finally \(u=r-R(B_1)=o(1)\) and \(u\ge1/(2\lambda)\) for large \(N\). Its denominator is coprime to \(G\) and has no prime power larger than \(Y\). Take \(T\) to be the smallest power of two at least \(Y\) and take the \(q_i\) to be the largest powers at most \(Y\) of all odd primes up to \(Y\) outside \(\mathcal P\). Now \(s/T=O(1/L)\), smaller than \(u\). The binary observation realizes \(u\) with denominators at most \(2Y^2<N/H\), coprime to \(G\), and with only prime factors at most \(Y\). These are disjoint from all earlier negative denominators. This gives a negative set \(B\supseteq B_0\) with \(R(B)=R(E)\). Its reduced subsum denominators are all coprime to \(G\), so the local property of \(E\) and positivity prove primitivity. This proves the desired upper bound for the deficit.

\newpage
\heading{Uniform bounds for inverse-zero-free sets}
For \(2\le b\le N\) let \(h(b)\) be the supremum of the masses of inverse-zero-free sets modulo \(b\). We need
\[
 \sup_{2\le b\le N}h(b)\le H+o(\lambda/\mu). \tag{1}
\]
We detail the change of parameters in HHKK, Lemma 3.3 and Theorem 3.4.

\sub{A dyadic estimate with a shrinking density}
For large \(b\), put \(\ell=\log b,\ w=\log\ell,\ \beta=w^{-1/100}\). Uniformly for integer \(t\ge\ell\), an inverse-zero-free set has fewer than \(\beta t\) elements in \((t/2,t]\) with a prime factor \(>\ell\). Otherwise clean those elements with ambient parameter \(t\). The cleaning loss is \(O(t(\log t)^{-1/25}\log\log t)=o(\beta t)\) uniformly, leaving a set \(U\) of size at least \(\beta t/2\) and mass between \(\beta/2\) and \(1\). The primes \(p>\ell\) dividing \(D_U\) have reciprocal sum at least \(\beta/2\) by counting multiples. Thus
\[
 \log D_U\ge(\beta/2)\ell\log\ell,
\]
giving \(b/D_U=o(\beta)\). Some multiple \(a\) of \(b\) satisfies \(a/D_U\in[\beta/8,\beta/4]\). The exact representation lemma applies, since \(\beta\log t\to\infty\) uniformly and \(|U|\ge t/(\log t)^2\). The inverses in the resulting nonempty subset sum to zero modulo \(b\), a contradiction.

Indeed the number of distinct such primes is at least \(\beta\ell/2\), yielding the displayed bound on the least common multiple. The target has denominator dividing \(D_U\), and every member of \(U\) is a unit modulo \(b\), so \(D_U\) is invertible there.

\sub{The mass bound}
The partial sums of the inverses in any order, including the initial zero, are distinct modulo \(b\), so \(|V|\le b-1\). Hence terms above \(b\) have total mass at most \(1\). Apply HHKK Lemma 3.2 to elements up to \(b\) with largest prime factor \(>Y=\ell^3(1+w)^2\), costing \(O(1)\). Among the remaining \(Y\)-smooth integers those exceeding \(Y^{2\log w}\) cost \(O(w^{-2}\log Y)=O(1)\) by HHKK Lemma 2.1. Below that threshold, \(O(w\log w)\) dyadic intervals suffice for the terms with a prime factor \(>\ell\), each contributing at most \(2\beta\) by the dyadic estimate, using integer powers of two for the right endpoints. The rest have mass bounded by the Mertens product at \(\ell\). We have proved
\[
 h(b)\le e^\gamma w+O(1+w^{.99}\log w).
\]
Together with \(h(b)\le1+\log b\) for bounded \(b\), this proves (1).

Here \(w\le\lambda\), and \((1+\lambda^{.99}\log\lambda)\mu/\lambda\to0\). Keeping this factor is needed when multiplying (1) by the weight of the excluded prime powers.

\sub{The counting bound}
A further uniform estimate will be useful. For \(t\ge\exp(5L^{4/5})\), if \(V\subseteq[t]\) is inverse-zero-free modulo any \(2\le b\le N\), then
\[
 |V|\ll t/\mu^2. \tag{2}
\]
In fact repeat the dyadic argument above on scales \(t'\ge\sqrt t\), this time with prime factors \(>L\) and \(\beta=\mu^{-2}\). The cleaning loss is \(o(\beta t')\), \(\beta\log t'\to\infty\), and \(\log D_U\ge(\beta/2)L\lambda\) implies \(b/D_U=o(\beta)\) uniformly. Summing the dyadic counts, the remaining elements are at most \(\sqrt t\) or are \(L\)-smooth above \(\sqrt t\). The latter count is at most \(O(t\lambda\exp(-\log t/(2\lambda)))\) by HHKK Lemma 2.1. Both are \(o(t/\mu^2)\).

In the dyadic sum one may start with the least power of two at least \(t\) and stop with the last upper endpoint at least \(\sqrt t\). Their sum is at most \(4t\). All statements in (2) are uniform in \(b\), since the only comparison with the modulus is \(b\le N\).
\newpage
\fontsize{10.2}{12}\selectfont
\heading{The missing prime powers}
Consider an extremal relation with positive and negative classes \(P,B\) and deficit \(d=N-c(N)\). The construction and HHKK Lemma 5.1 allow us to orient the signs so that
\[
 |P|=O(N\mu/\lambda),\qquad |B|=N-O(N\mu/\lambda).
\]
In particular \(R(B)=R(P)\ge\mu-\log\mu-O(1)\to\infty\), by putting \(|B|\) terms as far to the right as possible. Clean \(B\cap[NL^{-.03},N]\) to get \(F\), and set \(D=D_F\). Then \(|B\setminus F|=o(N/\lambda)\), \(R(F)\to\infty\) by the same harmonic argument, and \(R(F)\le.03\lambda+O(1)\).

For each prime \(p\), put \(\nu_p=v_p(D)\) and \(s_p=p^{\nu_p+1}\). Define
\[
 \rho=\sum_{s_p\le N}1/s_p,\qquad
 T=\{n\le N:n\nmid D\}=\bigcup_{s_p\le N}\{n\le N:s_p\mid n\}.
\]
Since \(T\cap F=\varnothing\), \(|T|=O(N\mu/\lambda)\). If \(Z(n)\) counts these divisors of \(n\), then \(\sum Z(n)\ge N\rho/2\) and \(\sum Z(n)^2\le N(\rho+\rho^2)\) by pairwise coprimality. Cauchy--Schwarz gives \(|T|\ge N\rho/(4(1+\rho))\), hence \(\rho=O(\mu/\lambda)\). First-order inclusion-exclusion with pair correction gives
\[
 |T|\ge N\rho-\pi(N)-N\rho^2/2=N\rho-o(N/\lambda). \tag{3}
\]

\sub{Grouping the positive denominators}
Group the positive terms by \(b=n/\gcd(n,D)\), writing
\[
 n=Q_b m,\qquad Q_b=\prod_{p\mid b} p^{\nu_p+v_p(b)},\qquad
 D_b=D\Big/\prod_{p\mid b}p^{\nu_p}.
\]
Here \(m\mid D_b\), \((m,b)=1\) and \(Dn^{-1}=(D_b/m)/b\). Since \(D_b\) is coprime to \(b\), a subset in one such group has reduced reciprocal denominator dividing \(D\) exactly when its cofactor inverses sum to zero modulo \(b\).

For \(b>1\) remove inclusion-minimal nonempty such subsets until none remain, and remove the \(b=1\) members as singletons. Each removed block has at most \(b\) elements, since its partial sums before the last term are distinct modulo \(b\). Thus each has mass at most \(b/Q_b\le1\). If their combined mass reached \(\lambda/L\), a first collection crossing it would have mass \(r\in[\lambda/L,1+\lambda/L]\) with denominator dividing \(D\). Exact representation in \(F\) is possible since \(R(F)\to\infty\) and \(R(F)\le\lambda\le Lr\). This gives a proper zero subsum as \(R(P)>2\), impossible. Thus the deleted mass is \(<\lambda/L\) and the deleted count is \(o(N/\lambda)\).

\sub{Bounding the positive mass}
All remaining groups have inverse-zero-free cofactors. Their mass in group \(b\) is at most \(h(b)/Q_b\). Put
\[
 a_p=\sum_{j\ge1} p^{-\nu_p-j}=1/(s_p(1-1/p))
\]
for primes with \(s_p\le N\). Then \(\sum a_p\le2\rho\), \(\prod(1+a_p)\le e^{2\rho}\). For groups supported only on primes \(p\le\lambda\), use \(h(b)\le1+\log b\). The total is at most
\[
 (e^{2\rho}-1)+e^{2\rho}\sum_{p\le\lambda,\ s_p\le N}
 \log p\sum_{j\ge1}j p^{-\nu_p-j}
 \ll (1+\mu)\rho=o(1).
\]
For groups involving at least one prime above \(\lambda\), summing their weights \(1/Q_b\) by marking one such prime gives at most
\[
 e^{2\rho}\sum_{p>\lambda,\ s_p\le N}a_p
 \le e^{2\rho}(1+O(1/\lambda))\rho .
\]
By (1), \(\rho=O(\mu/\lambda)\) and \(\lambda\rho^2=o(1)\), we obtain
\[
 R(P)=R(B)\le H\rho+o(1). \tag{4}
\]

The error \(o(\lambda/\mu)\) in (1) times \(O(\mu/\lambda)\) is \(o(1)\). Extending the sums over prime exponents to infinity only increases the upper bounds.
\newpage
\fontsize{10.5}{12.6}\selectfont
\heading{The weighted count and stability}
\lbl{The small sign class satisfies \(\lvert P\rvert=o(N/\lambda)\).} For groups involving two or more different primes, the sum of \(N/Q_b\) is \(O(N\rho^2)\) by expanding the product and using \(\sum a_p\le2\rho\). For single-prime groups with \(Q_b>S\) their count is at most \(N\Theta=o(N/\lambda)\). For the remaining groups, \(t=\lfloor N/Q_b\rfloor\ge\exp(5L^{4/5})\), and (2) bounds their combined size by \(O(N\rho/\mu^2)=o(N/\lambda)\). Include the already estimated deleted blocks to finish the count.

\sub{Cancellation}
Set \(x=1/H\) and \(w(n)=\max(0,1-xN/n)\). Use \(1\le xN/n+w(n)\) termwise. Since \(|B\cap T|\le|B\setminus F|=o(N/\lambda)\),
\[
 |B|\le xN R(B)+\sum_{n\le N}w(n)-\sum_{n\in T}w(n)+o(N/\lambda).
\]
For the full weight, sum over the integers above \(xN\) and use the harmonic sum estimate
\[
 \sum_{n\le N}w(n)=N-\lfloor xN\rfloor-xN\sum_{xN<n\le N}\frac1n
 =N-xN(1+\log H)+O(1).
\]
The weight lost on \(T\) compared with its cardinality satisfies
\[
 \sum_{n\in T}(1-w(n))
 \le\sum_{s_p\le N}\sum_{j\le N/s_p}\min(1,xN/(s_p j))
 \ll xN(1+\log H)\rho=o(N/\lambda).
\]
For the inner estimate, split at \(j=xN/s_p\) if this is at least \(1\), otherwise use \(N/s_p<H\). Hence by (3) the weight of \(T\) is at least \(N\rho-o(N/\lambda)\). Insert (4) and \(xH=1\). The terms \(xNH\rho\) and \(N\rho\) cancel, leaving
\[
 |B|\le N-\frac N H(1+\log H)+o(N/\lambda).
\]
Adding \(|P|=o(N/\lambda)\) gives the required lower bound on the deficit. Together with the construction on pages 3 and 4, this proves Theorem 1.\hfill\(\square\)

\sub{The shape of a near-maximizer}
The same estimates apply to any primitive relation with \(|A|=c(N)-o(N/\lambda)\). With \(D\) formed from its large sign class as on page 6, put
\[
 V_D=\{n\in[N]:n>N/H,\ n\mid D\}.
\]
Then \(\lvert B\mathbin{\triangle} V_D\rvert=o(N/\lambda)\). To see this, the nonnegative slack lost in the weight inequality is
\[
 \sum_{\substack{n\in B\\ n\le xN}}\left(\frac{xN}{n}-1\right)
 +\sum_{n\in V_D\setminus B}w(n)=o(N/\lambda).
\]
Indeed \(\sum_{n\in B\cap T}w(n)=o(N/\lambda)\) and any larger slack contradicts the assumed size by (3) and (4). Outside the interval \([(1-\varepsilon)xN,(1+\varepsilon)xN]\), each discrepancy except those in \(B\cap T\) costs at least \(\varepsilon/(1+\varepsilon)\). Inside, there are at most \(2\varepsilon xN+1\) integers. Thus for each fixed \(0<\varepsilon<1\),
\[
 \limsup_{N\to\infty}\frac{|B\mathbin{\triangle} V_D|}{N/H}\le 2\varepsilon .
\]
Let \(\varepsilon\) tend to zero. This proves Theorem 2.\hfill\(\square\)

\newpage
\normalsize
\setlength{\parskip}{5pt plus 0.6pt}
\heading{Checking the formal proof}
The ancillary project uses Lean and mathlib v4.37.1. All declarations below are in the namespace \texttt{EP319}. The formal proof maximizes the combined size of two disjoint sets with equal reciprocal sums and no smaller nontrivial pair with equal sums. Allowing the pair of empty sets gives the default value zero. The theorem \texttt{signed\_maximum} identifies this definition with the extremum for a single set carrying fixed signs.

\begin{center}
\small
\begin{tabular*}{0.98\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Signed formulation of the maximum & \texttt{signed\_maximum}\\
Mertens product estimate & \texttt{mertens\_proved}\\
Construction with small deficit & \texttt{construction\_proved}\\
Representation and large prime factors & \texttt{cleaning\_proved}, \texttt{factor\_proved}\\
Normalized limit and stability & \texttt{complete319}\\
Limit with constant \(\gamma+1\) & \texttt{constant319}\\
\bottomrule
\end{tabular*}
\end{center}

\sub{How the two arguments correspond}
The formal proof makes different auxiliary choices. For instance, it uses dyadic prime intervals for the construction, a mass condition \(2r\le R(F)\le r\log N\) for the representation step and a cutoff \((\log b)^{12}\) for the large prime factor estimate. These suffice for the same two theorems. The intermediate theorem \texttt{second\_order} isolates three analytic inputs. All three are proved in the combined sources.

\sub{Reproduction}
The script needs the separately licensed background modules in the companion Palomar source distribution. With elan and Python 3 installed, run these commands in the ancillary directory, supplying the path to the extracted companion project.
\begin{verbatim}
lake exe cache get
lake env python3 verify.py /path/to/erdos319-lean
\end{verbatim}
The script checks file hashes, rebuilds the local modules and audits the main results. Before the conversion to Lean's module system, all 65 modules of the original development passed local kernel replay relative to the external imports. The two conclusions use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The project adapts the \href{https://github.com/Ghuffy1/erdos319-sharp-deficit/tree/5063ffdff127ac82269c3147dfe16311c5fdb4a2}{Lean sources accompanying [3]}, including material credited there to H0W4RD-dev, SALT and \texttt{plby/lean-proofs}. The companion package preserves the upstream acknowledgments and licenses.

\sub{References}
{\small
\source{1}{P. Erd\H os and R. L. Graham, \href{https://mathweb.ucsd.edu/~ronspubs/80_11_number_theory.pdf\#page=39}{Old and New Problems and Results in Combinatorial Number Theory}, Monographies de L'Enseignement Math\'ematique 28 (1980), p.~43. See also \href{https://www.erdosproblems.com/319}{problem 319}.}
\source{2}{g-01234 (popular\_12345), \href{https://github.com/g-01234/erdos-319-density-one/blob/f55a25a29dcb17193918d27506be5e7a5b5d7d40/docs/proof.md}{density-one construction for problem 319} (2026). See also the \href{https://erdosproblems.ai/wiki/problems/unit_fractions/E0319}{problem record}.}
\source{3}{W. Howe, G. Huffman, J. Kohlmeyer and L. Kruer, \href{https://hexagonmath.org/pdf/2611.00753v1}{The sharp deficit in primitive signed reciprocal relations}, Hexagon 2611.00753v1 (2026), Sections 2--5 and Appendix A.}
\source{4}{Y. P. Liu and M. Sawhney, \href{https://doi.org/10.1093/imrn/rnaf382}{On further questions regarding unit fractions}, Int. Math. Res. Not. (2026), rnaf382, Proposition 5.2. See also \href{https://arxiv.org/abs/2404.07113}{arXiv:2404.07113}.}
}
\end{document}